\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=green!35!black,
  urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={A 3-Graph with Transcendental Tur\'an Density},
  pdfauthor={Heng Li, Hong Liu, Xizhi Liu},
  pdfsubject={Extremal hypergraph theory}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[enumerate,1]{label=\textnormal{(\roman*)}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\one}{\mathbf{1}}
\newcommand{\gbox}{g_*}
\DeclareMathOperator{\Forb}{Forb}

\title{A $3$-Graph with Transcendental Tur\'an Density}
\author{%
  Heng Li\thanks{School of Mathematics, Shandong University, Jinan, China,
    and Extremal Combinatorics and Probability Group (ECOPRO),
    Institute for Basic Science (IBS), Daejeon, South Korea.
    Email: \href{mailto:heng.li@sdu.edu.cn}{\texttt{heng.li@sdu.edu.cn}}.}
  \and
  Hong Liu\thanks{Academy of Mathematics and Systems Science,
    Chinese Academy of Sciences, Beijing, China.
    Email: \href{mailto:liuhong@amss.ac.cn}{\texttt{liuhong@amss.ac.cn}}.}
  \and
  Xizhi Liu\thanks{School of Mathematical Sciences,
    University of Science and Technology of China, Hefei, China.
    Email: \href{mailto:liuxizhi@ustc.edu.cn}{\texttt{liuxizhi@ustc.edu.cn}}.}%
}

\begin{document}
\maketitle

\begin{abstract}
We construct a $3$-uniform hypergraph
with transcendental Tur\'an density. This answers a question of Fox.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Tur\'an problem asks how many edges an $r$-uniform hypergraph
on $n$ vertices can have without containing any member of a prescribed
family of subgraphs. Let $r\ge2$ be an integer and let $\mathcal F$
be a nonempty family of finite $r$-uniform hypergraphs, or
\emph{$r$-graphs}, each with
at least one edge. The \emph{Tur\'an number} $\operatorname{ex}(n,\mathcal F)$
is the maximum number of edges in an $n$-vertex $r$-graph containing no
member of $\mathcal F$ as a subgraph. The \emph{Tur\'an density} of
$\mathcal F$ is defined by
\[
 \pi(\mathcal F)=\lim_{n\to\infty}
 \frac{\operatorname{ex}(n,\mathcal F)}{\binom nr}.
\]
The existence of this limit follows from the averaging argument of
Katona, Nemetz, and Simonovits~\cite{KNS}. We write $\pi(F)$ for
$\pi(\{F\})$.

For graphs, the Erd\H{o}s--Stone--Simonovits theorem~\cite{ESi,ESt}
gives
\[
 \pi(\mathcal F)=\min_{F\in\mathcal F}\pi(F)
 =1-\frac{1}{\chi(\mathcal F)-1},
 \qquad\text{where}\qquad
 \chi(\mathcal F)=\min_{F\in\mathcal F}\chi(F)
\]
and $\chi(F)$ denotes the chromatic number of $F$. Thus
$\pi(\mathcal F)$ is rational and is attained by a member of
$\mathcal F$.

Brown and Simonovits~\cite{BS} showed that the Tur\'an density of
any family can be approximated arbitrarily closely by those of its
finite subfamilies. Finite families give only countably many densities.
For every $r\ge3$, however, Pikhurko~\cite[Theorem~2]{Pik}
proved that the set of Tur\'an densities of arbitrary families of
$r$-graphs has the cardinality of the continuum. Answering a question
of Frankl, Peng, R\"odl, and Talbot~\cite[Question~6.1]{FPRT},
Liu and Pikhurko~\cite[Theorem~1.1]{LPI} showed that this set contains
$[1-\delta_r,1)$ for some $\delta_r>0$.

Even for finite families, the density need not be determined by
any one member. Confirming a conjecture of Mubayi and R\"odl~\cite{MR},
Balogh~\cite{Bal} constructed a finite family $\mathcal F$ of $3$-graphs
with $\pi(\mathcal F)<\min_{F\in\mathcal F}\pi(F)$. Mubayi and
Pikhurko~\cite{MP} obtained this inequality with just two $r$-graphs
for every $r\ge3$. Baber and Talbot~\cite[Question~31]{BT} asked,
in particular, whether every finite family $\mathcal F$ of $r$-graphs
has the same Tur\'an density as some $r$-graph $H$, possibly outside
$\mathcal F$ (see also Pikhurko~\cite[Question~26]{Pik}).

Conlon and Sch\"ulke~\cite{CS1,CS2} proved that for every $r\ge3$ the
set of Tur\'an densities of single $r$-graphs has infinitely many
accumulation points below $1$, including $1/2$ when $r=3$.
Chen and Liu~\cite{CLint,CLlarge} showed that the closure of this set
contains a nondegenerate interval for every $r\ge3$ and equals
$\{0\}\cup[r!/r^r,1]$ for all sufficiently large $r$.
In particular, uncountably many transcendental numbers arise as
limits of Tur\'an densities of single $3$-graphs. These results
leave open, however, whether the Tur\'an density of a single
$3$-graph can itself be transcendental.

Chung and Graham~\cite[p.~95]{CG} conjectured that every finite
family of $r$-graphs has rational Tur\'an density. Baber and
Talbot~\cite{BT} disproved this conjecture with a family of three
$3$-graphs. Independently, Pikhurko~\cite[Theorem~5]{Pik} obtained
an irrational density for a finite family in every uniformity $r\ge3$.
Answering a question of Baber and Talbot~\cite[Question~30]{BT},
Yan and Peng~\cite{YP} constructed a single $3$-graph with Tur\'an
density $\sqrt{3}/3$. Wu~\cite{Wu} obtained an irrational density
for a single $4$-graph.
Kam\v{c}ev, Letzter, and Pokrovskiy~\cite{KLP} proved that the tight
$3$-uniform cycle of length $\ell$ has Tur\'an density $2\sqrt{3}-3$
for all sufficiently large $\ell$ with $3\nmid\ell$. Bodn\'ar,
Le\'on, Liu, and Pikhurko~\cite{BLLP} extended this result to every
$\ell\ge7$ with $3\nmid\ell$.

The densities $\sqrt{3}/3$ and $2\sqrt{3}-3$ generate the same
quadratic field $\mathbb Q(\sqrt{3})$. Answering a question
of Grosu~\cite{Grosu}, Liu and
Pikhurko~\cite[Theorem~1.2]{LP} proved that for every $r\ge3$ the
algebraic Tur\'an densities of finite families of $r$-graphs have
unbounded degree over $\mathbb Q$. Using tree suspensions, Ai, Ding,
Liu, and Yang~\cite[Theorem~1.3]{ADLY} proved the same for single
$r$-graphs. Xiao and Yang~\cite[Theorem~1.1]{XY} showed that for
every $r\ge3$, every number field $K\subseteq\mathbb R$, and every
$\varepsilon>0$, there is an $r$-graph $F$ such that
\[
  1-\varepsilon<\pi(F)<1
  \qquad\text{and}\qquad
  \mathbb Q(\pi(F))=K.
\]

At the 2011 AIM workshop, Fox asked whether the Tur\'an
density of a single $r$-graph can be \emph{transcendental}. He
also asked the corresponding questions for finite and infinite
families~\cite[Section~3, Question~2]{MPS} (see also
Pikhurko~\cite[Question~27]{Pik}). For infinite families,
Pikhurko's cardinality theorem gives an affirmative answer for
every $r\ge3$. For all sufficiently large $r$, Li, Liu, and
Liu~\cite[Theorem~1.2]{LLL} constructed a finite family of
$r$-graphs with transcendental Tur\'an density. The transfer
theorem of Li and Liu~\cite[Theorem~1.1 and Proposition~7.1]{LL}
then gives a single $r$-graph with this property in the same range.

We answer Fox's question for a single $3$-graph.

\begin{theorem}\label{thm:main}
There exists a $3$-graph $F$ such that $\pi(F)$ is transcendental.
\end{theorem}

\paragraph{Proof sketch.}
Our main task is to construct a class $\mathcal C$ of $3$-graphs
defined by finitely many forbidden subgraphs such that
$\Lambda(\mathcal C):=\sup_{H\in\mathcal C}\lambda(H)$ is
transcendental. Here $\lambda(H)$ is the Lagrangian of $H$.
By real quantifier elimination, $\lambda(H)$ is algebraic for
every finite $H$. Thus a transcendental supremum can only be
approached by $3$-graphs of unbounded order. The transcendental
number in our construction comes from walks in the quadrant with
steps $\pm(1,0)$ and $\pm(1,-1)$. If $r_k$
counts the walks of length $k$ from the origin $o$ back to $o$,
then Appendix~\ref{sec:green-evaluation} gives
\[
 \gbox:=\sum_{k\ge0}\frac{r_k}{4^{k+1}}
       =22-\frac{1024}{15\pi}.
\]
Here $\pi$ denotes the circle constant.

To see how these walks enter a Lagrangian, suppose that every edge
of a $3$-graph meets a fixed set of vertices called roots. Once the
root weights are fixed, edges with two roots contribute linear terms
in the remaining weights, and edges with one root contribute
quadratic terms. We partition the remaining vertices into types
and impose local conditions on the links of the roots. These links
encode a weighted network. For fixed type masses, the network enters
our upper bound on the edge polynomial only through $Ja-E/2$, where
$a$ is the weight of the marked vertex (zero if there is none),
$J$ is the product of two root weights, and $E$ is a weighted sum
of squares
(Proposition~\ref{prop:network-realization}). On the box
$\{0,\ldots,n\}^2$ with $o$ marked, we eliminate the auxiliary
weights and complete the square to obtain
\[
 \max_{X\ge0}\left(JX_o-\frac c2 X^{\mathsf T}(4I-A_n)X\right)
   =\frac{J^2}{2c}\bigl((4I-A_n)^{-1}\bigr)_{oo},
\]
where $A_n$ is the adjacency matrix of the box for the steps above
and $c>0$ depends on the root weights. Expanding the inverse in
powers of $A_n/4$ counts return walks in the box, so the diagonal
entry tends to $\gbox$ as $n\to\infty$.
The difficulty is that deleting edges can destroy the box structure,
so our local conditions must also allow more general networks.
For the relevant root weights, none of these networks can
improve on $J^2\gbox/(2c)$. The key step is to map walks from
the marked vertex in an auxiliary graph injectively to walks
from $o$ in the quadrant (Lemma~\ref{lem:source-gain}).

The $3$-graphs admitting such a choice of roots form a class
$\mathcal C$ defined by finitely many forbidden subgraphs
(Proposition~\ref{prop:finite-basis}). We show that at the optimal root
weights and type masses, the boxes approach the bound without
exceeding the mass available in any type. Consequently,
\[
 \Lambda(\mathcal C)=\Psi(\gbox),
 \qquad\text{where}\qquad
 \Psi(g)=\max_{p\in\mathcal P}\bigl(\Phi_0(p)+g\Phi_1(p)\bigr),
\]
with $\mathcal P$ compact and semialgebraic over $\mathbb Q$ and
both $\Phi_0$ and $\Phi_1$ rational over $\mathbb Q$
(Proposition~\ref{prop:class}).
Since $\Phi_1>0$ on $\mathcal P$, the function $\Psi$ is strictly
increasing. By real quantifier elimination it is semialgebraic over
$\mathbb Q$.
If $\Psi(\gbox)$ were algebraic, so would be its unique preimage
$\gbox$, contrary to the transcendence of $\pi$.
Li, Liu, and Liu~\cite[Lemma~3.3]{LLL} give a finite family
$\mathcal G$ with $\pi(\mathcal G)=6\Lambda(\mathcal C)$.
Finally, Li and Liu~\cite{LL} construct from $\mathcal G$ a single
$3$-graph $F$ for which $\pi(F)$ is algebraic if and only if
$\pi(\mathcal G)$ is algebraic. Hence $\pi(F)$ is transcendental.

The paper is organized as follows. Section~\ref{sec:prelim} deduces
Theorem~\ref{thm:main} from Proposition~\ref{prop:class}.
Section~\ref{sec:lattice} establishes the sharp bound for weighted
networks. Section~\ref{sec:encoding} encodes these networks in
$3$-graphs and proves that finitely many forbidden subgraphs define
$\mathcal C$. Section~\ref{sec:optimization} determines
$\Lambda(\mathcal C)$, completing the proof of Proposition~\ref{prop:class}.
Appendix~\ref{sec:green-evaluation} evaluates the Green function
at the origin.

\section{Reduction to a Lagrangian supremum}\label{sec:prelim}

We deduce Theorem~\ref{thm:main} from a representation of the
Lagrangian supremum as a function of a single transcendental parameter.

\subsection{Notation and Lagrangians}

Write $[n]=\{1,\ldots,n\}$. For a family $\mathcal F$ of $3$-graphs,
let $\Forb(\mathcal F)$ denote the class of $3$-graphs containing
no subgraph isomorphic to a member of $\mathcal F$. For
$S\subseteq V(H)$, write $H[S]$ for the subgraph of $H$ induced by $S$.
The link of a vertex $v$ of $H$ is the graph on $V(H)\setminus\{v\}$
whose edges are the pairs $\{u,w\}$ with $\{u,v,w\}\in E(H)$.

The use of Lagrangians in hypergraph Tur\'an problems goes back to
independent work of Sidorenko~\cite{Sid} and Frankl and
F\"uredi~\cite{FF}. For a nonnegative vector $x$ indexed by $V(H)$, put
\[
 P_H(x)=\sum_{\{u,v,w\}\in E(H)} x_ux_vx_w
 \qquad\text{and}\qquad x(S)=\sum_{v\in S}x_v.
\]
If $x(V(H))=1$, we call $x$ a \emph{weighting} of $H$. The
\emph{Lagrangian} of $H$ and the \emph{Lagrangian supremum} of a
nonempty class $\mathcal D$ are, respectively,
\[
 \lambda(H)=\max_{x\text{ a weighting of }H}P_H(x)
 \qquad\text{and}\qquad
 \Lambda(\mathcal D)=\sup_{H\in\mathcal D}\lambda(H).
\]
We set $\lambda(H)=0$ if $H$ has no vertices. Write $e_j(x)$ for the
$j$th elementary symmetric polynomial in the entries of $x$ and
$K_q^{(3)}$ for the complete $3$-graph on $q$ vertices.

A blowup of $H$ replaces each vertex by a nonempty class and
each edge by the complete tripartite $3$-graph on the corresponding
classes. If the class proportions tend to $x$, the edge density tends
to $6P_H(x)$, whose maximum is $6\lambda(H)$
(see Keevash~\cite[Section~3]{Keevash}).

\subsection{The key proposition and the main theorem}

The transcendental constant in our construction comes from the
return probabilities of a walk in the quadrant. Let $T$ be the
graph on $\mathbb Z_{\ge0}^2$ with steps $\pm(1,0)$ and $\pm(1,-1)$,
and put $o=(0,0)$. The walk chooses each step with probability $1/4$
and is killed upon leaving the quadrant. Its transition matrix on
the quadrant is $\mathsf P=A_T/4$, where $A_T$ is the adjacency
matrix of $T$. Our normalized Green function at $o$ is
\begin{equation}\label{eq:corner}
 \gbox=\frac14\sum_{k\ge0}(\mathsf P^k)_{oo}
       =22-\frac{1024}{15\pi},
\end{equation}
where the evaluation is proved in Appendix~\ref{sec:green-evaluation}.

The next proposition reduces the supremum over $3$-graphs of unbounded
order to a maximum over a fixed number of real variables. All the
data of this optimization problem are defined over $\mathbb Q$ except
for the single parameter $\gbox$.

\begin{proposition}\label{prop:class}
There exists an effectively computable nonempty finite family
$\mathcal F$ of $3$-graphs, each containing at least one edge,
such that $\mathcal C=\Forb(\mathcal F)$ satisfies
\begin{equation}\label{eq:sup-rep}
 \Lambda(\mathcal C)=\Psi(\gbox),\qquad
 \text{where}\qquad
 \Psi(g)=\max_{p\in\mathcal P}\bigl(\Phi_0(p)+g\Phi_1(p)\bigr).
\end{equation}
Here $\mathcal P$ is a nonempty compact semialgebraic set defined
over $\mathbb Q$, and $\Phi_0$ and $\Phi_1$ are rational functions
over $\mathbb Q$ without poles on $\mathcal P$. Moreover,
$\Phi_1>0$ on $\mathcal P$.
\end{proposition}

\begin{lemma}\label{lem:arithmetic}
If $\Psi$ is as in Proposition~\ref{prop:class} and $g$ is a
transcendental real number, then $\Psi(g)$ is transcendental.
\end{lemma}
\begin{proof}
Suppose that $\alpha=\Psi(g)$ is algebraic. Since $\Phi_1>0$ on $\mathcal P$,
\[
  g=\min_{p\in\mathcal P}\frac{\alpha-\Phi_0(p)}{\Phi_1(p)}.
\]
Indeed, the ratio is at least $g$ for every $p\in\mathcal P$,
with equality at every maximizer of $\Phi_0+g\Phi_1$.
By real quantifier elimination (Basu~\cite[Theorem~2.1]{Basu}),
the range of the ratio is semialgebraic over the real algebraic
numbers. Every finite endpoint of such a set is algebraic, since
the signs of the defining polynomials are locally constant away
from their zeros. In particular, $g$ is algebraic, a contradiction.
\end{proof}

Two results connect Proposition~\ref{prop:class} to the Tur\'an
density of a single $3$-graph. The first realizes the Lagrangian
supremum, up to a factor of six, as the density of a finite family.

For a $3$-graph $F_0$, let $\operatorname{Ext}(F_0)$ consist, up to
isomorphism, of all $3$-graphs $Q$ on at most
$|V(F_0)|+\binom{|V(F_0)|}{2}$ vertices containing a copy $F_0'$ of
$F_0$ such that every pair in $V(F_0')$ lies in an edge of $Q$.
This family is finite and effectively computable. It is nonempty
since we may complete each uncovered pair of $F_0$ to an edge
with a distinct new vertex.

\begin{lemma}[Li, Liu, and Liu {\cite[Lemma~3.3]{LLL}}]\label{lem:pair-covering}
Let $\mathcal F$ be a nonempty finite family of $3$-graphs, each
containing an edge. Suppose that $\mathcal C=\Forb(\mathcal F)$
contains a $3$-graph with an edge. Then
\[
 \pi(\mathcal G)=6\Lambda(\mathcal C),
 \qquad\text{where}\qquad
 \mathcal G=\bigcup_{F_0\in\mathcal F}\operatorname{Ext}(F_0).
\]
\end{lemma}

The second result, due to Li and Liu, replaces a finite forbidden
family by a single forbidden hypergraph while preserving the
transcendence of the density. We state the $3$-uniform case.

\begin{theorem}[Li and Liu {\cite[Theorem~1.1 and Proposition~7.1]{LL}}]\label{thm:transfer}
Let $\mathcal G$ be a nonempty finite family of $3$-graphs, each
with at least one edge. There is a computable integer
$m_0=m_0(\mathcal G)$ such that, given $\mathcal G$ and any integer
$m\ge m_0$, one can effectively construct a $3$-graph $F$ satisfying
$\pi(F)=\Phi_{m,3}(\pi(\mathcal G))$, where
\[
 \Phi_{m,3}(a)=\max_{0\le s\le1}
 \left\{1-\frac{3s^2}{m}+\frac{2s^3}{m^2}-(1-a)(1-s)^3\right\}
 \qquad (0\le a\le1).
\]
For every such $m$ and every $a\in[0,1]$, $\Phi_{m,3}(a)$ is
algebraic if and only if $a$ is algebraic.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $\mathcal F$ and $\mathcal C=\Forb(\mathcal F)$ as in
Proposition~\ref{prop:class}. By Lindemann's theorem~\cite{Lindemann}
and~\eqref{eq:corner}, $\gbox$ is transcendental. Hence
$\Lambda(\mathcal C)=\Psi(\gbox)$ is transcendental by
Lemma~\ref{lem:arithmetic}. In particular, $\Lambda(\mathcal C)>0$,
so $\mathcal C$ contains a $3$-graph with an edge.

By Lemma~\ref{lem:pair-covering}, the finite family $\mathcal G$
of pair-covering extensions satisfies
\[
 \pi(\mathcal G)=6\Lambda(\mathcal C)=6\Psi(\gbox).
\]
The family $\mathcal G$ is nonempty and effectively computable,
and each member contains an edge. Applying Theorem~\ref{thm:transfer}
with $m=m_0(\mathcal G)$ gives the required $3$-graph $F$, since
$\pi(\mathcal G)$ is transcendental.
\end{proof}

It remains to prove Proposition~\ref{prop:class}. Although the
maximum defining $\Psi(\gbox)$ is attained, no $H\in\mathcal C$
attains $\Lambda(\mathcal C)$, since $\lambda(H)$ is algebraic
for every finite $H$ by real quantifier elimination.

\section{A variational problem on the quadrant}\label{sec:lattice}

We first express $\gbox$ as a limit of maxima of quadratic
polynomials on finite boxes. Since deleting edges of a $3$-graph
can destroy the box structure, we then extend the sharp bound to
the more general networks needed in Section~\ref{sec:encoding}.

\subsection{Quadratic optimization on finite boxes}\label{subsec:box}

For a finite graph $D$ of maximum degree at most four, write
$L_D=4I-A_D$, where $A_D$ is its adjacency matrix. For every real
vector $X$ indexed by $V(D)$,
\begin{equation}\label{eq:dirichlet}
 X^{\mathsf T}L_DX
 =\sum_{uv\in E(D)}(X_u-X_v)^2
  +\sum_{v\in V(D)}(4-\deg_D v)X_v^2.
\end{equation}
In a finite region of $T$, each missing direction thus contributes
the square of the weight at its endpoint.

Let $Q_n=\{0,\ldots,n\}^2$ for $n\ge1$, and put $A_n=A_{T[Q_n]}$
and $L_n=4I-A_n$. From any starting point, $n+1$ consecutive steps
to the east force the walk to leave $Q_n$. Thus every row sum of
$(A_n/4)^{n+1}$ is at most $1-4^{-(n+1)}$, so $A_n$ has spectral
radius less than $4$ and $L_n$ is positive definite. Let $e_o$ be
the unit vector at $o$ and put
\[
 G_n=L_n^{-1}e_o=\frac14\sum_{k\ge0}(A_n/4)^k e_o
 \qquad\text{and}\qquad g_n=(G_n)_o.
\]
Since $G_n$ is nonnegative, the unconstrained maximizer below is
feasible. For $J\ge0$ and $c>0$, completing the square gives
\begin{equation}\label{eq:box-optimum}
 \max_{X\ge0}\left(JX_o-\frac c2 X^{\mathsf T}L_nX\right)
   =\frac{J^2}{2c}g_n,
 \qquad\text{attained at } X_n=\frac Jc G_n.
\end{equation}
The entry $(A_n^k)_{oo}$ counts the walks in $T[Q_n]$ of length $k$
from $o$ to $o$. Every finite walk in $T$ lies in some box, so
$g_n\uparrow\gbox$ by monotone convergence.

\subsection{Weighted networks and local constraints}

Each edge in~\eqref{eq:dirichlet} contributes a squared difference
and each missing direction contributes a squared weight. We want
to recover these terms from the links of roots in a $3$-graph.
The origin will be represented by a marked vertex of weight $a$.
An edge containing this vertex and two roots contributes $Ja$,
where $J$ is the product of their weights. The links of individual
roots give rise to an energy $E$ in place of $cX^{\mathsf T}L_nX$.
In view of~\eqref{eq:box-optimum}, our goal is to prove
\[
 Ja-\frac E2\le\frac{J^2}{2c}\gbox
\]
under the hypotheses of Lemma~\ref{lem:source-gain}, with $a=0$
if there is no mark.

Four matchings encode the four possible steps. Their conductances
depend on the root weights and may differ. To obtain the same
effective conductance $c$ in every direction, we replace each lattice
edge by a chain using each matching once (Figure~\ref{fig:chains}).
We also record coordinates to enforce the boundary conditions.
We allow both incomplete chains and missing coordinates so that the
rules are preserved under edge deletion.

A network consists of finitely many \emph{data vertices} and $K$
layers of pairs, grouped into four matching blocks of $M$ layers
each and two coordinate blocks of $\kappa$ layers each. We take
\begin{equation}\label{eq:analytic-constants}
 M=512,\qquad \kappa=8M,\qquad\text{and}\qquad K=4M+2\kappa=20M.
\end{equation}
The choice of $M$ will allow us to meet the type mass constraints
in Section~\ref{sec:optimization}. The larger multiplicity $\kappa$
penalizes missing coordinates. Each data vertex has a type in
\[
 \mathcal T=\{B,P_{01},P_{23},C_{13},C_{02},O_h,O_v\}.
\]
Each symbol also denotes the corresponding vertex set. The \emph{bases}
in $B$ represent lattice points. Vertices of the $P$- and $C$-types
subdivide lattice edges, and those in $O_h$ and $O_v$ record
coordinates. We may mark at most one vertex, which must be a base.

Each layer is a graph on the vertices of its active types, each
type having a prescribed sign. Its edges, called \emph{structural
pairs}, join vertices of opposite signs. The rules below ensure
that every component is a star, possibly a single vertex.

The following identity explains the choice of stars. Give each
data vertex $x$ weight $X_x\ge0$. In one layer let $P$ and $N$
be the total weights of the positive and negative vertices,
respectively, and let $R_C$ be the difference of these totals
within a component $C$. Suppose the link of a root on the data
vertices consists of all structural pairs and all same-sign pairs
of active vertices in distinct components. The total weight of
these pairs is
\begin{equation}\label{eq:star-identity}
 \frac12\left(P^2+N^2-\sum_C R_C^2\right).
\end{equation}
Indeed, the diagonal terms and the same-sign pairs within components
cancel, and the opposite-sign pairs within a star are precisely its
edges. In a matching, a pair $xy$ gives $R_C^2=(X_x-X_y)^2$ and
an isolated vertex $x$ gives $R_C^2=X_x^2$, the two kinds of
terms in~\eqref{eq:dirichlet}.

\paragraph{The four matching blocks.}
The two chains in Figure~\ref{fig:chains}, read from left to right,
represent the steps $\mathrm E=(1,0)$ and $\mathrm D=(1,-1)$.
Their reversals represent $\mathrm W=-\mathrm E$ and
$\mathrm U=-\mathrm D$, respectively. Each chain uses all four
colors once. For each color $b\in\{0,1,2,3\}$, the table
gives the active types and permitted pairs in every layer of its block.
\[
\begin{array}{c|cc|l}
 b&\text{positive types}&\text{negative type}&\text{permitted pairs}\\ \hline
 0&B,C_{02}&P_{01}&B P_{01},\ P_{01}C_{02}\\
 1&B,C_{13}&P_{01}&B P_{01},\ P_{01}C_{13}\\
 2&B,C_{02}&P_{23}&B P_{23},\ P_{23}C_{02}\\
 3&B,C_{13}&P_{23}&B P_{23},\ P_{23}C_{13}
\end{array}
\]
For each color $b$, the union of the structural pairs over its
$M$ layers must be a matching. A pair in this union counts as one
edge of color $b$, regardless of how many layers contain it. Across
all colors, each vertex in $P_{01}\cup P_{23}$ is incident with at most
one edge to $B$ and at most one to $C_{13}\cup C_{02}$. Edges of
different colors count separately even if their endpoints coincide.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.53cm,y=1cm,font=\small,
base/.style={circle,draw,fill=black,inner sep=1.8pt},
inner/.style={circle,draw,fill=white,inner sep=1.8pt},
segment/.style={semithick},col/.style={midway,above=1pt,font=\footnotesize}]
\begin{scope}[shift={(-3.45,-1.77)},x=1.0cm,y=1.03cm]
 \foreach \ii in {0,1}{
  \foreach \jj in {0,1,2}{\draw[black!45] (\ii,\jj)--++(1,0);}
  \foreach \jj in {1,2}{\draw[black!45] (\ii,\jj)--++(1,-1);}
 }
 \draw[->,>=stealth,semithick,shorten >=2.1pt] (1,1)--node[midway,above] {$\mathrm E$} (2,1);
 \draw[->,>=stealth,semithick,shorten >=2.1pt] (1,1)--node[midway,above right=-1pt] {$\mathrm D$} (2,0);
 \foreach \ii in {0,1,2}{\foreach \jj in {0,1,2}{\fill (\ii,\jj) circle (1.6pt);}}
 \draw (0,0) circle (3.5pt);
 \node[below left=0pt] at (0,0) {$o$};
\end{scope}
\foreach \y/\move/\ct/\a/\b/\c/\d in {0/E/13/0/1/3/2,-1.39/D/02/1/0/2/3}{
  \node[anchor=east] at (-0.36,\y) {$\mathrm{\move}$};
  \draw[segment] (0,\y) -- node[col] {$\a$} (1,\y)
                        -- node[col] {$\b$} (2,\y)
                        -- node[col] {$\c$} (3,\y)
                        -- node[col] {$\d$} (4,\y);
  \foreach \x in {0,4}{\node[base,label=below:$B$] at (\x,\y) {};}
  \node[inner,label=below:$P_{01}$] at (1,\y) {};
  \node[inner,label=below:$C_{\ct}$] at (2,\y) {};
  \node[inner,label=below:$P_{23}$] at (3,\y) {};
}
\end{tikzpicture}
\caption{The two forward moves in the quadrant and their realizations
as chains. Numbers above edges give the colors, and labels below
vertices give the types.}
\label{fig:chains}
\end{figure}

At a base we call the four possible incidences \emph{ports}.
The first colors for $\mathrm E,\mathrm D,\mathrm W$, and
$\mathrm U$ are $0,1,2$, and $3$, respectively.

From a given port, the matching and type restrictions determine
each successive edge uniquely whenever it exists. A
chain reaching a base after four edges is a \emph{full chain} and
defines a move. Its two base endpoints may coincide. If an edge
is missing, the preceding segment is a \emph{stub}, of length zero
if the first edge is missing. Deleting all bases from the union
of the four matchings leaves only subpaths of
$P_{01}$--$C_{13}$--$P_{23}$ or $P_{01}$--$C_{02}$--$P_{23}$.
Thus distinct full chains and stubs share no nonbase vertex,
where a full chain and its reverse are counted only once.

\paragraph{The two coordinate blocks.}
The matchings determine the possible moves at each base.
We check their effect on coordinates locally by recording the
predecessor relation in each coordinate.
For each $\alpha\in\{h,v\}$ there is a block of $\kappa$ layers in
which only $O_\alpha$ and $B$ are active, with signs $+$ and $-$,
respectively. The union of the structural pairs in this block must
define a partial function $\alpha:B\to O_\alpha$. Thus a base $x$
may have a horizontal owner $h(x)$ and a vertical owner $v(x)$.
We call $x$ \emph{complete} if both owners exist.

For a full chain oriented from $x$ to $y$ in the forward direction,
the owners satisfy the following relations.
\[
\begin{array}{c|cc}
 \text{move}&\text{horizontal}&\text{vertical}\\ \hline
 \mathrm E&h(x)\to h(y)&v(x)=v(y)\\
 \mathrm D&h(x)\to h(y)&v(y)\to v(x)
\end{array}
\]
Each entry applies whenever both owners in that entry exist,
independently of the other entry. Each coordinate vertex may
have at most one incoming neighbor, called its \emph{parent}.
A self-arrow is allowed, and several moves may induce the same arrow.

If a base $p$ is marked, we impose two boundary conditions.
Whenever $h(x)$ and $h(p)$ exist and are equal, neither $\mathrm W$
nor $\mathrm U$ may start at $x$. Whenever $v(x)$ and $v(p)$ exist
and are equal, $\mathrm D$ may not start at $x$. These restrictions
apply to full chains even if the other endpoint is incomplete.
Stubs are allowed. In particular, every violation of the rules can
be witnessed by present incidences and marks.

\subsection{Energy estimates}

For layer $r$, write $w_r\ge0$ for its weight, $\mathcal K_r$ for
its components, and $\sigma_r(x)$ for the sign of an active vertex
$x$. Define the signed masses and the energy by
\[
 R_{r,C}=\sum_{x\in C}\sigma_r(x)X_x
 \qquad\text{and}\qquad
 E=\sum_{r=1}^K w_r\sum_{C\in\mathcal K_r}R_{r,C}^2.
\]
Let $E_{\mathrm{net}}$ be the contribution of the four matching
blocks. For each color $b$ assume that the mean layer weight $u_b$
in its block is positive. Put
\[
 W_b=Mu_b,\qquad R(u)=\sum_{b=0}^3\frac1{W_b},
 \qquad\text{and}\qquad c=\frac1{R(u)}.
\]
In each matching block, replacing every layer by the union matching
cannot increase $E_{\mathrm{net}}$. Indeed, the endpoints of each
added pair $xy$ were isolated in that layer, so $(X_x-X_y)^2$
replaces $X_x^2+X_y^2$.

After this replacement, each edge of color $b$ has conductance
$W_b$. Regardless of its direction, a full chain uses each color
once and so has resistance $R(u)$. For successive weights
$X_0,\ldots,X_4$ and colors $b_1,\ldots,b_4$, Cauchy--Schwarz gives
\[
 \sum_{i=1}^4 W_{b_i}(X_{i-1}-X_i)^2
 \ge\frac{(X_0-X_4)^2}{\sum_{i=1}^4 1/W_{b_i}}
 =c(X_0-X_4)^2.
\]
Equality holds when $X_{i-1}-X_i$ is proportional to $1/W_{b_i}$,
that is, when the weights interpolate linearly in cumulative resistance.

Consider a stub starting at $x$ and ending at a vertex of weight
$X$. If the missing edge has color $b$, the terminal vertex is
isolated in every layer of block $b$. Its contribution $W_bX^2$
equals the energy of an edge of color $b$ to a vertex of weight
zero. The resulting path has resistance at most $R(u)$, so the
stub contributes at least $cX_x^2$. These singleton terms are
distinct since stubs share no nonbase vertex and stubs of length
zero at the same base have different missing colors. Summing gives
\begin{equation}\label{eq:network-reduction}
 E_{\mathrm{net}}\ge
 c\sum_{\text{full chains }xy}(X_x-X_y)^2
 +c\sum_{x\in B} m_xX_x^2,
\end{equation}
where $m_x$ is the number of stubs starting at $x$.
A full chain occupies two ports and is counted once, even if its
endpoints coincide.

\subsection{The sharp bound}

Return walks determine the optimal value in~\eqref{eq:box-optimum}.
To bound the total mass of the optimizer, we also need to count
walks from $o$ to all possible endpoints. Put
$f(i,j)=(i+1)(j+1)$ on the quadrant and extend $f$ by zero outside it.
Summing over the four steps gives $(I-\mathsf P)f=\one/2$, where
$\one$ is the constant function $1$ on the quadrant. Hence
\[
 \sum_{k=0}^m\mathsf P^k\one=2(f-\mathsf P^{m+1}f)\le2f.
\]
Evaluating at $o$ and letting $m\to\infty$, we obtain
\begin{equation}\label{eq:green}
 \frac14\le\gbox
 =\frac14\sum_{k\ge0}(\mathsf P^k)_{oo}
 \le\frac14\sum_{k\ge0}\sum_{z\in V(T)}(\mathsf P^k)_{oz}
 \le\frac12.
\end{equation}
The first inequality comes from the walk of length zero.

The mass bound in the next lemma will be needed for the lower
bound in Section~\ref{sec:optimization}.

\begin{lemma}\label{lem:source-gain}
Let $J\ge0$ and fix nonnegative layer weights such that the mean
weight in each of the six blocks lies in $[\ell,2\ell]$ for some
$\ell>0$. For any finite network satisfying the above rules, let
$a$ be the weight of the marked base, or zero if no base is marked.
Then
\[
 Ja-\frac E2\le\frac{J^2\gbox R(u)}2.
\]
There is a sequence of such weighted networks for which the left-hand
side converges to the right-hand side and the total weight of each
type is at most $JR(u)$ in every network.
\end{lemma}

\begin{proof}
\textit{The upper bound.}
By completing the square in $a$, it suffices to prove
$E\ge ca^2/\gbox$. We may assume that a base $p$ is marked.
We first estimate the energy due to missing coordinates.
Let $D$ be the set of incomplete bases. Each $x\in D$ is isolated
in every layer of at least one coordinate block. Since
$c\le M\ell/2$ and $\kappa=8M$, we have
\[
 E-E_{\mathrm{net}}\ge\kappa\ell\sum_{x\in D}X_x^2
 \ge16c\sum_{x\in D}X_x^2.
\]
If $p\in D$, then $E\ge16ca^2\ge ca^2/\gbox$ by~\eqref{eq:green}.

Suppose now that $p$ is complete. We will construct a finite
graph $H$ with weights $\xi$ and a locally injective homomorphism
$\phi:H\to T$ such that $\phi(p)=o$, $\xi_p=a$, and
$E\ge c\xi^{\mathsf T}L_H\xi$.

Join two complete bases whenever a full chain connects them, and
let $A$ be the component of $p$ in this graph. Neither $h(p)$ nor
$v(p)$ has a parent. Indeed, an incoming arrow at $h(p)$ would
yield a forbidden $\mathrm W$ or $\mathrm U$ move, and one at $v(p)$
would yield a forbidden $\mathrm D$ move.

For a coordinate vertex $z$ whose successive parents lead to $h(p)$
or $v(p)$, let $d(z)$ be the number of steps required. Uniqueness of
parents ensures that if $z\to z'$ and either depth is defined, then
both are defined and $d(z')=d(z)+1$. Starting at $p$ and following
chains in $A$, we see that
\[
 \phi(x)=\bigl(d(h(x)),d(v(x))\bigr)
\]
is defined on $A$, maps $p$ to $o$, and sends every move within $A$
to its prescribed step in $T$. In particular, no such move is a loop.
For a chain from $A$ to an incomplete base, the step from its endpoint
in $A$ also stays in the quadrant by the boundary conditions.

To obtain $H$, keep the edges within $A$. For each chain leaving
$A$, replace its incomplete endpoint by a new leaf of the same
weight. The prescribed step determines the image of this leaf
under $\phi$. Write $\xi$ for the
resulting weights. The degree deficit of each vertex of $A$ counts
its stubs. Each $x\in D$ gives rise to at most four leaves of
weight $X_x$, each with deficit three. Their contribution to
$c\xi^{\mathsf T}L_H\xi$ from the second sum in~\eqref{eq:dirichlet}
is at most $12cX_x^2$. The coordinate layers contribute at least
$16cX_x^2$ for each such $x$, so~\eqref{eq:network-reduction}
gives $E\ge c\xi^{\mathsf T}L_H\xi$.

Each vertex of $H$ has at most one neighbor in each direction.
Thus $\phi$ is injective on each neighborhood. Starting at $p$,
we can recover each successive vertex of a walk from its projection.
Hence distinct walks from $p$ project to distinct walks from $o$,
and returns to $p$ project to returns to $o$. By~\eqref{eq:green}
and the symmetry of $A_H$, the vector
\[
 F=\frac14\sum_{k\ge0}(A_H/4)^ke_p
\]
satisfies $\sum_v F_v\le1/2$ and $F_p\le\gbox$, where $e_p$ is the
unit vector at $p$. Telescoping gives $L_HF=e_p$. Applying
Cauchy--Schwarz to the positive semidefinite form of $L_H$ gives
\[
 a^2=(\xi^{\mathsf T}L_HF)^2
 \le(\xi^{\mathsf T}L_H\xi)(F^{\mathsf T}L_HF)
 \le\frac{\gbox E}{c},
\]
as required.

\smallskip\noindent\textit{Approaching the upper bound.}
We realize the optimizer from Section~\ref{subsec:box} with $c=1/R(u)$.
Take the points of $Q_n$ as bases, mark $o$, and give the bases
weights $X_n=JR(u)G_n$. Extend $X_n$ by zero to $\mathbb Z^2$.

For every $z\in\mathbb Z^2$ and $d\in\{\mathrm E,\mathrm D\}$ with
at least one of $z,z+d$ in $Q_n$, insert the corresponding chain
with three new internal vertices. If the chain crosses the boundary
in either direction, omit only the exterior base and its incident
edge. Include each remaining edge in all layers of its color and
interpolate the internal weights linearly in cumulative resistance,
using zero at an omitted endpoint.
The terminal singleton then supplies exactly the contribution
of the omitted edge. Thus every boundary stub has total resistance
$R(u)$ when its terminal singleton is included.

Take distinct vertices $h_0,\ldots,h_n$ in $O_h$ and distinct
vertices $v_0,\ldots,v_n$ in $O_v$. For each $(i,j)\in Q_n$, set
$h((i,j))=h_i$ and $v((i,j))=v_j$. Include each ownership pair
in every layer of its block. To make the coordinate energy zero, set
\[
 X_{h_i}=\sum_{j=0}^n X_n(i,j)
 \qquad\text{and}\qquad
 X_{v_j}=\sum_{i=0}^n X_n(i,j).
\]
Every coordinate star has signed mass zero. The parent arrows form
the paths $h_0\to\cdots\to h_n$ and $v_0\to\cdots\to v_n$, and the
boundary conditions hold at $i=0$ and $j=0$. Hence the network
satisfies all the rules.

By symmetry of $A_n$, the sum of the entries of $G_n$ counts
weighted walks from $o$ in $T[Q_n]$. Thus~\eqref{eq:green} gives
\[
 s_n:=\sum_z X_n(z)=JR(u)\sum_{z\in Q_n}(G_n)_z
 \le \frac{JR(u)}4\sum_{k\ge0}\sum_{z\in V(T)}(\mathsf P^k)_{oz}
 \le \frac{JR(u)}2.
\]
For fixed $d\in\{\mathrm E,\mathrm D\}$ and a fixed internal
position, the interpolated weight is
$\theta X_n(z)+(1-\theta)X_n(z+d)$ with $\theta$ independent of $z$.
Its sum over $z\in\mathbb Z^2$ is $s_n$ by translation invariance,
since omitted chains contribute zero. Thus the total weights of
the types $B,P_{01},P_{23},C_{13},C_{02},O_h,O_v$, in order, are
\[
 s_n(1,2,2,1,1,1,1).
\]
Each is at most $JR(u)$.

The interpolation gives equality in~\eqref{eq:network-reduction},
including at the boundary. Since the coordinate stars contribute
zero,~\eqref{eq:dirichlet} gives $E=cX_n^{\mathsf T}L_nX_n$.
By~\eqref{eq:box-optimum},
\[
 Ja-\frac E2=\frac{J^2R(u)}2g_n
 \longrightarrow\frac{J^2R(u)}2\gbox.\qedhere
\]
\end{proof}

\section{Encoding weighted networks in 3-graphs}\label{sec:encoding}

Edges with two roots specify the types and the mark. The links of
individual roots encode the layers of Section~\ref{sec:lattice}.
We show that finitely many forbidden subgraphs enforce the rules
and derive a sharp bound on the edge polynomial.

\subsection{Roots and type declarations}

We use three sets of root labels. The \emph{special roots} in $S$
represent the network layers. The \emph{active generic roots} in
$W_L$ join data vertices of different types, favoring a distribution
of mass across all seven types. Pairs of \emph{passive roots} in
$W_R$ declare the types. As in Li, Liu, and
Liu~\cite[Sections~4.6--4.7]{LLL}, each declaration is witnessed by
an edge. Deleting edges may erase a declaration but cannot change
one type into another.

Put $N=K^4$ and take
\[
 \mathcal Q=S\sqcup W_L\sqcup W_R,\qquad
 |S|=K,\quad |W_L|=N,\quad |W_R|=31N,\quad\text{and}\quad
 q=|\mathcal Q|=32N+K.
\]
Following the partition of the layers, divide $S=[K]$ into four
matching blocks $S_0,S_1,S_2,S_3$ of size $M$ and two coordinate
blocks $S_h,S_v$ of size $\kappa$.

Choose a matching of size $7N$ in $W_R$ and partition its edges into
families $\mathcal M_\nu$ of size $N$, one for each type $\nu\in\mathcal T$.
Reserve the pair $\{1,2\}$ of special root labels for the mark.
Writing $ij$ for $\{i,j\}$, set
\[
 \mathcal J=\{\{1,2\}\},\qquad
 \Gamma=\mathcal J\cup\bigcup_{\nu\in\mathcal T}\mathcal M_\nu,
 \qquad\text{and}\qquad
 \mathcal U=\binom{\mathcal Q}{2}\setminus\Gamma.
\]
In particular, $\Gamma$ is a matching. We call the pairs in
$\mathcal U$ \emph{neutral}.

A \emph{partial rooting} of a $3$-graph $H$ is an injection
$\mu\colon D\to V(H)$ for some $D\subseteq\mathcal Q$.
We identify each root $\mu(i)$ with its label $i$. The other vertices
of $H$ are the \emph{data vertices}. For each such vertex $x$, define
its \emph{two-root link} by
\[
 L_\mu(x)=\{ij\in\tbinom D2\mid \{\mu(i),\mu(j),x\}\in E(H)\}.
\]
Each pair in $L_\mu(x)\cap\mathcal M_\nu$ declares $x$ to have type $\nu$.
If $\{1,2\}\in L_\mu(x)$, then $x$ is marked and is declared to have type $B$.
A data vertex is \emph{declared} if it receives a type and
\emph{undeclared} otherwise. We require that no vertex receive two
different types and that at most one vertex be marked. When all
roots are present, the largest possible two-root links of an unmarked
vertex of type $\nu$ and of the marked base are, respectively,
\[
 D_\nu=\mathcal U\cup\mathcal M_\nu
 \qquad\text{and}\qquad E_B=D_B\cup\mathcal J.
\]

For $r\in D$, the \emph{data link} of $r$ consists of the pairs of
data vertices $x,y$ such that $\{\mu(r),x,y\}\in E(H)$.
A partial rooting is \emph{admissible} if it satisfies the preceding
requirements and the following four rules.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item Every edge contains a root. Triples of roots are unrestricted.
The data link of each passive root is empty, even on pairs involving
undeclared vertices.

\item In the data link of an active generic root, two declared
vertices can be adjacent only if their types differ.

\item In the data link of a special root $r$, two declared vertices
can be adjacent only if both are active in layer $r$. The pairs of
opposite signs in this link are the structural pairs of layer $r$.
Their types must be among those allowed in Section~\ref{sec:lattice}.
The unions of the structural pairs over the layers of each block
must satisfy the matching, path, and ownership rules of that section.
The resulting full chains and parent arrows must satisfy the
coordinate and boundary conditions.

\item For each special root $r$, let $\mathcal K_r$ be the set of
components of the structural graph in its own data link on the
declared vertices active in layer $r$, including isolated vertices.
Two such vertices of the same sign may be adjacent in this link only
if they lie in distinct members of $\mathcal K_r$.
\end{enumerate}
Rules (ii)--(iv) concern only declared vertices. An unused special root
label contributes no structural pairs. Full chains are determined by
the four block matchings, but the components in (iv) are taken
separately in each layer.

Let $\mathcal C$ be the class of $3$-graphs with an admissible
partial rooting.

\subsection{A finite forbidden family}

For a fixed rooting, each violation has a small witness. We must
also account for the possibility of assigning further root labels.

\begin{proposition}\label{prop:finite-basis}
There exists an effectively computable nonempty finite family
$\mathcal F$ of $3$-graphs, each containing at least one edge, such that
\[
 \mathcal C=\Forb(\mathcal F).
\]
\end{proposition}

\begin{proof}
The class $\mathcal C$ is closed under taking subgraphs. Indeed,
restricting an admissible partial rooting to a subgraph preserves
the types of all vertices that remain declared. Deletions can only
remove marks, structural pairs, full chains, and parent arrows.
They cannot merge structural components, so (iv) is preserved as well.

Admissibility is decidable and invariant under isomorphisms preserving
root labels. We verify the bounded-witness criterion of Li, Liu, and
Liu~\cite[Proposition~4.7]{LLL}. Fix an inadmissible partial rooting
$\mu$ of $H$. We claim that there is a set $U$ of at most $13$
data vertices such that, with $W=\operatorname{im}\mu\cup U$, every
subgraph $H'$ of $H$ and every admissible partial rooting $\mu'$
of $H'$ extending $\mu$ satisfy
\[
 W\subseteq V(H')\quad\text{and}\quad H'[W]=H[W]
 \quad\Longrightarrow\quad \operatorname{im}\mu'\cap U\ne\varnothing.
\]

Indeed, let $U$ consist of the data vertices witnessing one violation.
The roots in $W$ retain their labels under $\mu'$. If $H'[W]=H[W]$
and every vertex of $U$ remains unrooted, the same edges still
witness the violation. It therefore suffices to bound $|U|$.

Conflicting declarations, two marks, a violation of (i) or (ii),
and a forbidden pair of types in (iii) each involve at most three
data vertices. Two incident structural pairs suffice to witness either
a matching conflict or the assignment of two owners to a base in
one block. The same bound applies if a vertex in $P_{01}\cup P_{23}$
has two edges to $B$ or two to $C_{13}\cup C_{02}$.
If none of these violations occurs,
each structural component is a star or a singleton. A violation
of (iv) is then witnessed by two leaves and their common center.

A full chain uses at most five data vertices. An $\mathrm E$ move
whose endpoints have distinct vertical owners is witnessed by
the chain and those two owners. A boundary violation requires
the chain, the marked base, and the owner it shares with the
initial base. Thus seven data vertices suffice in either case.
Two distinct parents of a coordinate vertex are witnessed by
two full chains and at most three coordinate vertices, giving
$2\cdot5+3=13$.

Thus $H[W]$ is a witness on at most $q+13$ vertices. The criterion
applies with $w=q+13$ and yields a computable finite family $\mathcal F$
with $\mathcal C=\Forb(\mathcal F)$. Every edgeless $3$-graph admits
the empty rooting. Every partial rooting of $K_{q+3}^{(3)}$ leaves
at least three data vertices, any three of which span an edge,
contrary to (i). Thus $\mathcal F$ is nonempty and each member
contains an edge.
\end{proof}

\subsection{The edge polynomial and the network energy}

We first ensure that all $q$ root labels are present. To
\emph{complete} an admissibly rooted $H$, add a root for each
unused label, include all triples of roots, and add all neutral
pairs to every two-root link. Give the new roots empty data links.
Completion creates no declarations, marks, or structural pairs,
so the rooting remains admissible. Extending any weighting by zero
on the new roots shows that the Lagrangian cannot decrease.

When every data vertex of a completed $H$ is declared, the structural
pairs define a network as in Section~\ref{sec:lattice}. For a nonnegative
weight vector $\mathbf w$ on $V(H)$, let $z_i=w_{\mu(i)}$ be the
weight of root $i$. Give each data vertex $x$ weight $X_x=w_x$
and each layer $r$ weight $w_r=z_r$. Write $y_\nu$ for the total
weight of the vertices of type $\nu$ and $a$ for the weight of
the marked base, or zero if there is none. Put
\[
 Z=z(S),\qquad \omega=z(W_L),\qquad\text{and}\qquad J(z)=z_1z_2.
\]
For each $\nu\in\mathcal T$, write
\[
 F_\nu(z)=\sum_{ij\in \mathcal M_\nu}z_i z_j
 \qquad\text{and}\qquad
 L_\nu(z)=e_2(z)-J(z)-\sum_{\eta\ne\nu}F_\eta(z).
\]
Thus $L_\nu(z)$ is the total weight of the pairs in $D_\nu$.
At a special root $r$, let $P_r(y)$ and $N_r(y)$ be the sums of
$y_\nu$ over the active types of positive and negative sign,
respectively. Set
\[
 \mathcal T_z(y)=\omega e_2(y)
       +\frac12\sum_{r\in S}z_r\bigl(P_r(y)^2+N_r(y)^2\bigr).
\]
For fixed root weights $z$ and type masses $y$, the network
enters the following bound only through $J(z)a-E/2$.

\begin{proposition}\label{prop:network-realization}
Let $H$ be a completed, admissibly rooted $3$-graph in which
every data vertex is declared. For every nonnegative weight vector
$\mathbf w$ on $V(H)$, we have
\begin{equation}\label{eq:atomic}
 P_H(\mathbf w)\le e_3(z)+\sum_\nu L_\nu(z)y_\nu+\mathcal T_z(y)
                 +J(z)a-\frac E2.
\end{equation}
Conversely, for each network satisfying the rules of
Section~\ref{sec:lattice}, there is such a $3$-graph $H$ realizing
the network for which equality holds in~\eqref{eq:atomic}
simultaneously for all nonnegative weight vectors $\mathbf w$.
\end{proposition}

\begin{proof}
We group the edges by the number of roots they contain. The root
clique contributes $e_3(z)$. By the definitions of $D_\nu$ and
$E_B$, edges with two roots contribute at most
$\sum_\nu L_\nu(z)y_\nu+J(z)a$. Among edges with one root, those
at active generic roots contribute at most $\omega e_2(y)$.
At a special root $r$, adding all permitted
same-sign pairs leaves the structural components unchanged.
Thus, by~\eqref{eq:star-identity}, the weight of its data link is at most
\[
 \frac12\left(P_r(y)^2+N_r(y)^2-\sum_{C\in\mathcal K_r}R_{r,C}^2\right).
\]
Multiplying by $z_r$ and summing over $r\in S$, we see that
the data links of the special roots contribute at most
$\mathcal T_z(y)-\omega e_2(y)-E/2$. Since every edge meets the
roots, summing these bounds gives~\eqref{eq:atomic}.

Conversely, fix a network and adjoin a clique on the $q$ roots.
Give each unmarked vertex of type $\nu$ the two-root link $D_\nu$
and the marked base, if present, the link $E_B$. The data links
of passive roots are empty, and those of active generic roots
consist of all pairs of different types. At each special root
the data link consists of the structural pairs of its layer and all
same-sign pairs of active vertices in distinct components.
These choices realize the prescribed network and make each bound
an equality, independently of the weights.
\end{proof}

\section{The Lagrangian supremum}\label{sec:optimization}

We now prove Proposition~\ref{prop:class} for $\mathcal C=\Forb(\mathcal F)$
as in Proposition~\ref{prop:finite-basis}. For the upper bound, we
control the root weights and assign types to all undeclared vertices
so that we can apply Lemma~\ref{lem:source-gain} to $Ja-E/2$
in~\eqref{eq:atomic}. The lemma allows the type masses to vary.
For the lower bound, we must approach the same network optimum
with the type masses prescribed by a maximizer of our upper bound.

\subsection{Localization of optimal weights}

The clique on the roots gives a lower bound on the Lagrangian
of every completed $3$-graph. We use this bound to show that the
root weights are nearly equal at any optimum. Recall that
$M=512$, $K=20M$, $N=K^4$, and $q=32N+K$, so $q>10^{12}$ and
$q>10^6K$. For the root clique, $P_{K_q^{(3)}}(z)=e_3(z)$. Averaging
any two entries of a weighting cannot decrease $e_3$, so the
uniform weighting is optimal and
\[
 p(q):=6\lambda(K_q^{(3)})=1-\frac3q+\frac2{q^2}.
\]
Put $a_q=p(q)/6=(q-1)(q-2)/(6q^2)$.

Let $x$ be an optimal weighting of a nonempty $3$-graph $H$.
Transferring mass between any two vertices of positive weight
shows that the corresponding partial derivatives of $P_H$ are
equal. By homogeneity their common value is $3\lambda(H)$.
The derivative at $v$ is the total weight of the pairs in its link,
which is at most $(1-x_v)^2/2$. Thus
\begin{equation}\label{eq:maximum-weight}
 \max_{v\in V(H)}x_v\le 1-\sqrt{6\lambda(H)}.
\end{equation}

\begin{lemma}\label{lem:localize}
Consider an optimal weighting of a completed $3$-graph $H\in\mathcal C$.
Let $z_i$ be the weight of root $i$, let $s=\sum_i z_i$, and put $t=1-s$.
Then $s>0$. Moreover, with $\rho_i=z_i/s$ and $x=t/s$, we have
\[
 x\le\frac2q
 \qquad\text{and}\qquad
 \left|\rho_i-\frac1q\right|\le\frac{16}{q^2}
 \quad\text{for every root }i.
\]
\end{lemma}

\begin{proof}
The clique on the roots gives $\lambda(H)\ge a_q>0$.
Since every edge meets the roots, $s>0$.
By~\eqref{eq:maximum-weight} and
$p(q)=(1-1/q)(1-2/q)>(1-2/q)^2$, we have $b:=\max_i z_i<2/q$.
Consequently,
\[
 \eta:=z(S\cup W_L)\le(K+N)b<\frac{2(K+N)}q<\frac18.
\]

Suppose $t>0$ and choose a data vertex $v$ of positive weight.
Each pair in its link consists of two roots or of a root in
$S\cup W_L$ and a data vertex. By optimality and the bound
$2e_2(z)\le(1-1/q)s^2$,
\[
 p(q)\le6\lambda(H)=2\partial_vP_H\le(1-1/q)s^2+2\eta t.
\]
Substituting $s=1/(1+x)$ and $t=x/(1+x)$ and using $p(q)>7/8$ gives
\[
 \frac32x\le[p(q)-2\eta]x^2+2[p(q)-\eta]x
 \le\frac{2(1-1/q)}q<\frac2q.
\]
Thus $x<4/(3q)$. This also holds if $t=0$.

To bound the spread of the root weights, put $a=\min_i z_i$ and
$D=b-a$. We may assume $D>0$. Consider transferring mass from a root
$i$ of weight $b$ to a root $j$ of weight $a$. If all triples with
two roots were present, the edges with at least two roots would
contribute $e_3(z)+te_2(z)$, with initial directional derivative
$D(s-a-b)+tD=D(1-a-b)$. At a data vertex only a missing root pair
containing $j$ but not $i$ can reduce this derivative. There is at
most one such pair since all neutral pairs are present and $\Gamma$
is a matching. The total loss is at most $tb$. Edges with just one
root contribute at least $-t^2/2$ to the derivative. Since the
directional derivative at the optimum is nonpositive,
\[
 D(1-a-b)\le tb+t^2/2.
\]
As $a\le b<2/q$ and $t\le2s/q$, we obtain
$D\le2(tb+t^2/2)\le12s/q^2$.
The mean root weight is $s/q$, so $|z_i-s/q|\le D$ for every $i$.
Dividing by $s$ proves the lemma.
\end{proof}

For the normalized root weights, put
\[
 \mathcal R_q=\left\{\rho\in\mathbb R^q:
 \sum_i\rho_i=1\ \text{and}\quad
 \left|\rho_i-\frac1q\right|\le\frac{16}{q^2}
 \text{ for every }i\right\}.
\]
For $\rho\in\mathcal R_q$, all six block means lie in
$[3/(4q),5/(4q)]$. Thus Lemma~\ref{lem:source-gain} applies with
$\ell=3/(4q)$, and the four matching block means $u_i$ satisfy
$R(u)\le16q/(3M)<6q/M$.

From now on we evaluate $J$, $F_\nu$, and $L_\nu$ at $\rho$.
Write $\omega=\rho(W_L)$, $Z=\rho(S)$, $F_-=\min_\nu F_\nu(\rho)$,
and $F_+=\max_\nu F_\nu(\rho)$. To bound the gain from declaring
a type and the cost of modifying the data links, we use
\[
 \begin{gathered}
 \frac1{40}\le\omega\le\frac1{24},\qquad Z\le\frac{2K}q,
 \qquad\text{and}\qquad \frac1{2q^2}\le J\le\frac2{q^2},\\
 \frac1{40q}\le F_-\le F_+\le\frac1{24q}
 \qquad\text{and}\qquad F_+-F_-\le\frac{64N}{q^3}<\frac2{q^2}.
 \end{gathered}
\]
Indeed, $\omega$ is a sum of $N$ coordinates, $J=\rho_1\rho_2$,
and each $F_\nu(\rho)$ is a sum of $N$ products of two coordinates.
In particular, $F_+-F_-$ is at most
$N\bigl((1+16/q)^2-(1-16/q)^2\bigr)/q^2$.

\subsection{The upper bound}

Normalize the root mass to $1$ and write $x$ for the resulting
total mass of the data vertices. Restoring total mass $1$ divides
the edge polynomial by $(1+x)^3$. With this normalization we can
now specify the set and functions in~\eqref{eq:sup-rep}.

Let $\mathcal P$ consist of all pairs $(\rho,y)$ with
$\rho\in\mathcal R_q$, $y_\nu\ge0$ for every $\nu\in\mathcal T$,
and $x=\sum_{\nu\in\mathcal T}y_\nu\le2/q$. Define
\[
 \Phi_0(\rho,y)=\frac{e_3(\rho)+\sum_\nu L_\nu y_\nu+
                     \mathcal T_\rho(y)}{(1+x)^3}
 \qquad\text{and}\qquad
 \Phi_1(\rho,y)=\frac{J^2R(u)}{2(1+x)^3}.
\]
The set $\mathcal P$ is nonempty, compact, and semialgebraic over
$\mathbb Q$. Both functions are rational over $\mathbb Q$ and have
no poles on $\mathcal P$, since $u_i\ge3/(4q)$ for every $i$.
Moreover, $\Phi_1>0$ throughout $\mathcal P$. For $g\in\mathbb R$, put
\[
 \Psi(g)=\max_{(\rho,y)\in\mathcal P}
             \bigl(\Phi_0(\rho,y)+g\Phi_1(\rho,y)\bigr).
\]

\begin{proof}[Proof that $\Lambda(\mathcal C)\le\Psi(\gbox)$]
Fix $H\in\mathcal C$ with an admissible partial rooting and let
$H^+$ be its completion. Divide an optimal weighting of $H^+$ by
its total root mass $s$ to obtain $\mathbf w$. By
Lemma~\ref{lem:localize}, the resulting root weights $\rho$ lie in
$\mathcal R_q$ and the total weight $x$ of all data vertices is
at most $2/q$.

Proposition~\ref{prop:network-realization} requires every data
vertex to have a type. We modify $H^+$ one vertex at a time,
keeping $\mathbf w$ fixed. Let $d_\nu$ be the current mass of
the vertices declared to have type $\nu$. For an undeclared
vertex $v$, choose a type $\nu$ minimizing $d_\nu$. Then
$d_\nu\le x/7$ since $\sum_\eta d_\eta\le x$.

Add $\mathcal M_\nu$ to the two-root link of $v$. In each special
root's data link, delete all pairs incident with $v$. In each active
generic root's data link, delete the pairs joining $v$ to declared
vertices of type $\nu$. These changes give $v$ type $\nu$ without
marking it or creating any structural pair. The generic links
satisfy (ii), so the rooting remains admissible.

The added triples contribute $w_v F_\nu$ to the normalized polynomial.
The deletions at generic and special roots cost at most $w_v\omega d_\nu$
and $w_v Zx$, respectively. Thus the change is at least
\[
 w_v(F_\nu-\omega d_\nu-Zx)
 \ge w_v\bigl[F_--(\omega/7+Z)x\bigr]
 \ge w_v\left(\frac1{100q}-\frac{4K}{q^2}\right)\ge0.
\]
Repeat this operation, updating the masses $d_\nu$ at each step,
until all data vertices are declared. The resulting completed
$3$-graph $H'$ has type masses $y$ with $\sum_\nu y_\nu=x$, so
$(\rho,y)\in\mathcal P$. Applying Proposition~\ref{prop:network-realization}
to $H'$ and Lemma~\ref{lem:source-gain} to its network, we obtain
\[
 \begin{aligned}
  \lambda(H)&\le\lambda(H^+)
      =\frac{P_{H^+}(\mathbf w)}{(1+x)^3}
      \le\frac{P_{H'}(\mathbf w)}{(1+x)^3}\\
     &\le\Phi_0(\rho,y)+\gbox\Phi_1(\rho,y)\le\Psi(\gbox).
 \end{aligned}
\]
Taking the supremum over $H\in\mathcal C$ gives
$\Lambda(\mathcal C)\le\Psi(\gbox)$.
\end{proof}

\subsection{The lower bound}

In the approximating networks of Lemma~\ref{lem:source-gain}, each
type has total weight at most $JR(u)$. Since $J\le 2/q^2$ and
$R(u)<6q/M$,
\[
 JR(u)\le\frac{12}{Mq}=\frac3{128q}<\frac1{32q}.
\]
We show that every maximizer supplies enough mass for each type.
We then distribute any surplus over isolated vertices.

\begin{lemma}\label{lem:maximizer-budget}
If $(\rho,y)$ attains the maximum defining $\Psi(\gbox)$, then
$y_\nu>1/(32q)$ for every $\nu\in\mathcal T$.
\end{lemma}

\begin{proof}
Fix a maximizer $(\rho,y)$ and suppose $y_j\le1/(32q)$ for some
type $j$. We show that the objective increases either by transferring
mass to $j$ from another type or by increasing $y_j$ alone.
Keep $\rho$ fixed and write $\partial_\nu=\partial/\partial y_\nu$.
Each special root $r$ contributes at most $\rho_r x$ to
$\partial_\nu\mathcal T_\rho$. Hence
\[
 0\le\partial_\nu\mathcal T_\rho-\omega(x-y_\nu)\le Zx
 \qquad\text{and}\qquad
 0\le\mathcal T_\rho(y)\le(\omega+Z)x^2/2\le x^2/2.
\]
Put $L_-=\min_\nu L_\nu$, $L_+=\max_\nu L_\nu$, and
$a_0=e_3(\rho)+J^2\gbox R(u)/2$. Since $\gbox\le1/2$, we have
$J^2\gbox R(u)/2\le6/(Mq^3)$. Also, $\max_i\rho_i<2/q$ and
$\sum_i\rho_i^2\ge1/q$ give
\[
 e_2(\rho)\ge\frac12-\frac1q
 \qquad\text{and}\qquad
 e_2(\rho)-3e_3(\rho)=\sum_i\rho_i^2(1-\rho_i)
             \ge\frac1q-\frac2{q^2}.
\]
As $L_-\ge e_2(\rho)-J-6F_+$ and $L_+-L_-=F_+-F_-$, it follows that
\[
 \frac14\le L_-\le L_+\le\frac12
 \qquad\text{and}\qquad L_+-L_-\le\frac2{q^2}.
\]
Combining these estimates gives
\[
 \begin{aligned}
 \Delta:=L_--3a_0
 &\ge e_2(\rho)-3e_3(\rho)-J-6F_+-\tfrac32 J^2\gbox R(u)\\
 &\ge\frac3{4q}-\frac4{q^2}-\frac{18}{Mq^3}>\frac2{3q}.
 \end{aligned}
\]

If $y_i\ge1/(16q)$ for some $i$, transferring mass from $i$ to $j$
preserves $x$. The directional derivative of the numerator of
$\Phi_0+\gbox\Phi_1$ at $y$ is
\[
 \begin{aligned}
 L_j-L_i+(\partial_j-\partial_i)\mathcal T_\rho
 &\ge\omega(y_i-y_j)-2/q^2-Zx\\
 &\ge\frac1{1280q}-\frac{2+4K}{q^2}>0.
 \end{aligned}
\]
Otherwise $x<7/(16q)<2/q$, so we may increase $y_j$ alone. In this case,
\[
 \begin{aligned}
 (1+x)^4\partial_j(\Phi_0+\gbox\Phi_1)
  &=(1+x)(L_j+\partial_j\mathcal T_\rho)
       -3\left(a_0+\sum_\nu L_\nu y_\nu+\mathcal T_\rho\right)\\
  &\ge\Delta-(3L_+-L_-)x-3\mathcal T_\rho\\
  &\ge\frac2{3q}-\frac{5x}4-\frac{3x^2}2>0.
 \end{aligned}
\]
Both cases contradict maximality.
\end{proof}

\begin{proof}[Proof that $\Lambda(\mathcal C)\ge\Psi(\gbox)$]
Choose $(\rho,y)$ attaining the maximum in~\eqref{eq:sup-rep}
at $g=\gbox$. Give each layer $r\in S$ weight $\rho_r$ and take
$0<\varepsilon<J^2\gbox R(u)/2$.
Lemma~\ref{lem:source-gain} gives a finite network with
$Ja-E/2\ge J^2\gbox R(u)/2-\varepsilon>0$, so it has a marked base.
For each type $\nu$, its total weight in this network is at most
$JR(u)$, and $JR(u)<1/(32q)<y_\nu$ by the estimate above and
Lemma~\ref{lem:maximizer-budget}. Distribute the remaining mass
$r_\nu$ equally among $n$ new unmarked vertices of type $\nu$
with no structural pairs. Each forms a singleton in every layer in which
it is active, so the additional energy is at most
\[
 \frac Zn\sum_\nu r_\nu^2\le\frac{Zx^2}n<2\varepsilon
\]
for sufficiently large $n$.

By Proposition~\ref{prop:network-realization}, there is a $3$-graph
$H\in\mathcal C$ realizing this network and attaining equality
in~\eqref{eq:atomic} with root weights $\rho$.
Dividing all weights by $1+x$ gives a probability weighting of value
at least
\[
 \Phi_0(\rho,y)+\gbox \Phi_1(\rho,y)-\frac{2\varepsilon}{(1+x)^3}
 =\Psi(\gbox)-\frac{2\varepsilon}{(1+x)^3}.
\]
Letting $\varepsilon\downarrow0$ gives $\Lambda(\mathcal C)\ge\Psi(\gbox)$
and completes the proof of Proposition~\ref{prop:class}.
\end{proof}

\section*{Declaration of AI use}

The proof presented in this paper was generated by GPT 6 Astra. The authors used Codex 6.3 Astra to help draft and polish the manuscript.

\clearpage
\appendix
\section{Evaluation of the corner Green function}\label{sec:green-evaluation}

With $(x,y)=(i+j,j)$, walks in $T$ become square-lattice walks
in $x\ge y\ge0$. We derive the return count of
Gouyou-Beauchamps~\cite[Propri\'et\'es~2 and~3]{GB} and sum
the series in~\eqref{eq:corner}.

\begin{lemma}\label{lem:four-step-green}
For the quadrant graph $T$ and its corner $o=(0,0)$,
\[
 \gbox=\sum_{k\ge0}\frac{(A_T^k)_{oo}}{4^{k+1}}
       =22-\frac{1024}{15\pi}.
\]
\end{lemma}

\begin{proof}
In the coordinates above, put
$(u,v)=(x-y+1,x+y+3)=(i+1,i+2j+3)$.
This identifies the quadrant with the pairs of integers $1\le u<v$
of the same parity. The allowed steps are precisely the moves
$(u,v)\mapsto(u\pm1,v\pm1)$
that preserve these inequalities. Thus walks from $o$ correspond to
pairs of nearest-neighbor walks on the positive integers starting
at $1$ and $3$ that never occupy the same position at the same time.
Their separation stays even, so they cannot exchange order without
meeting.

\smallskip\noindent\textit{Counting returns.}
Only even return times are possible. Let $a_{uv}(n)$ count walks of
length $2n$ from $u$ to $v$ on the positive integers. Reflection at
zero gives $a_{11}(n)=\binom{2n}{n}-\binom{2n}{n+1}=:C_n$.
Appending two down-steps to the walks counted by $a_{13}(n)$ gives
precisely the return walks from $1$ of length $2n+2$ that avoid $1$
at time $2n$. Thus $a_{13}(n)=a_{31}(n)=C_{n+1}-C_n$.
Similarly, prefixing two up-steps and appending two down-steps to
the walks counted by $a_{33}(n)$ gives precisely the return walks
from $1$ of length $2n+4$ that avoid $1$ at times $2$ and $2n+2$.
By inclusion--exclusion, $a_{33}(n)=C_{n+2}-2C_{n+1}+C_n$.

Walks of length $2n$ from $1$ to $3$ and from $3$ to $1$ must meet.
Exchanging their tails at the first meeting gives a bijection with
intersecting pairs of return walks from $1$ and $3$, respectively
(see Gessel and Viennot~\cite[proof of Lemma~5]{GV}). Hence
\[
 (A_T^{2n})_{oo}
 =\det\begin{pmatrix}a_{11}(n)&a_{13}(n)\\a_{31}(n)&a_{33}(n)\end{pmatrix}
 = C_nC_{n+2}-C_{n+1}^2.
\]

\smallskip\noindent\textit{Evaluating the series.}
With $c_n=C_n/4^n$, we have
$\gbox=4\sum_{n\ge0}(c_nc_{n+2}-c_{n+1}^2)$.
We seek a telescoping difference $D_n-D_{n+1}$ with
$D_n=\frac8{15}p_nc_nc_{n+1}$. Substituting
$c_{n+1}/c_n=(2n+1)/(2n+4)$ reduces the required identity to
\[
 4(n+2)(n+3)p_n-(2n+1)(2n+3)p_{n+1}=45.
\]
The cubic $p_n=(4n+5)(32n^2+80n+33)$ satisfies this identity, so
\[
 4(c_nc_{n+2}-c_{n+1}^2)
 =\frac{6c_nc_{n+1}}{(n+2)(n+3)}
 =D_n-D_{n+1}.
\]
Since $D_0=22$, it remains to evaluate $\lim_{n\to\infty}D_n$.

Put $w_n=(n+1)c_n=4^{-n}\binom{2n}{n}$ and
$I_m=\int_0^{\pi/2}\sin^m\theta\,d\theta$.
Integration by parts gives $I_m=(m-1)I_{m-2}/m$ for $m\ge2$. Thus, for $n\ge1$,
\[
 I_{2n-1}=\frac1{2nw_n},\qquad
 I_{2n}=\frac\pi2w_n,\qquad\text{and}\qquad
 I_{2n+1}=\frac1{(2n+1)w_n}.
\]
The inequalities $I_{2n+1}\le I_{2n}\le I_{2n-1}$ give
$2n/(2n+1)\le\pi n w_n^2\le1$. It follows that
$n^3c_nc_{n+1}\to1/\pi$. As $p_n/n^3\to128$, we conclude that
\[
 \gbox=22-\lim_{n\to\infty}D_n
      =22-\frac{1024}{15\pi}.\qedhere
\]
\end{proof}

\end{document}